\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,fancyhdr}
\usepackage[left=25mm,right=25mm,top=28mm,bottom=25mm,headheight=22pt,headsep=16pt,footskip=28pt]{geometry}
\definecolor{Ink}{HTML}{162E44}
\definecolor{Sea}{HTML}{06645D}
\definecolor{Note}{HTML}{42576C}
\definecolor{Line}{HTML}{A3B8C2}
\usepackage[colorlinks=true,linkcolor=Sea,citecolor=Sea,urlcolor=Sea,
  pdftitle={Bounded continued fractions for powers of seven},
  pdfauthor={Ziheng Wang},pdfsubject={Signed folds, three multiplicity bounds and a denominator obstruction}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Line}\leaders\hrule height .45pt\hfill}}
\newcommand{\sect}[2]{\par\addvspace{10pt}\noindent{\sffamily\large\bfseries\color{Sea}#1\quad\color{Ink}#2}\par\nobreak\vspace{2pt}\noindent\ignorespaces}
\newcommand{\tagline}[1]{\par\addvspace{5pt}\noindent{\color{Ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\headrow}[1]{\textsf{\small\bfseries\color{Ink}#1}}
\newcommand{\Lean}[1]{\texttt{\small #1}}
\newcommand{\key}[1]{\textcolor{Sea}{\textbf{#1}}}
\begin{document}
\vspace*{3pt}
\noindent{\LARGE\bfseries\color{Ink}Bounded continued fractions\\[3pt]for powers of seven}\par
\vspace{5pt}
\noindent{\sffamily\color{Sea}Multiplicity and an obstruction to denominator multiplication}\par
\smallskip\noindent Ziheng Wang\par\smallskip
\noindent\textbf{Abstract.}
For $q=7^n$ we construct at least $4\cdot 2^j$ distinct reduced fractions of denominator $q$ with all partial quotients at most five, whenever $n=c\,2^j$ with $c$ odd and $c\le73$. We obtain the same count with bound four for $c\le53$ and with bound three for $c\le39$. A signed folding argument propagates the count for arbitrary $j$. We also prove a general obstruction to lifting folded numerators to a multiple of the denominator. Both results are verified in Lean.

\sect{1}{The result}
For integers $0<p<q$ with $\gcd(p,q)=1$, let $H(p,q)$ be the largest quotient in the Euclidean algorithm starting from $(q,p)$, including the last exact division. Equivalently, write $p/q=[0;a_1,\ldots,a_s]$ with $a_s\ge2$ and take $H=\max_i a_i$. Set
\[
 N_K(q)=\#\{p\in\mathbb{Z}: 0<p<q,\ \gcd(p,q)=1,\ H(p,q)\le K\}.
\]

\tagline{Theorem 1}
If $c$ is a positive odd integer and $j\ge0$, then
\begin{equation}\label{eq:count}
 \boxed{\displaystyle N_K\bigl(7^{c\,2^j}\bigr)\ \ge\ 2^{j+2}}\qquad
 \text{for each applicable row below.}
\end{equation}
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rcll@{}}
\toprule
\headrow{Bound $K$}&\headrow{Odd part $c$}&\headrow{Initial exponent range}&\headrow{Lean theorem}\\
\midrule
3 & $c\le39$ & $1\le n\le40$ & \Lean{Seven.many\_3}\\
4 & $c\le53$ & $1\le n\le54$ & \Lean{Seven.many\_4}\\
5 & $c\le73$ & $1\le n\le74$ & \Lean{Seven.many\_5}\\
\bottomrule
\end{tabular}
\end{center}
\noindent For instance, $n=47$ is covered at bound four. One numerator is
\[
 \begin{aligned}
  p&=2002844289035987393922892535583558381216,\\[-2pt]
  7^{47}&=5243338316756303634461458718861951455543 .
 \end{aligned}
\]
There are 129 quotients, starting with 2 and ending with 3. At $n=47\cdot2^{10}$, the theorem gives at least 4096 numerators at this same bound.

\tagline{Scope}
Komatsu treated odd parts through 11 at bound three \cite{K,M}. For repeated folding see Dubno \cite{D}. Shulga gives bound six for all powers of seven \cite{S}. At bound five, the December 12 edition of \cite{M} covers odd parts through 41 and $n=43,86$. It reports later certificates of Correia \cite{C} for odd parts 43 and 45, leaving 47 as the first exponent outside those two results. At bounds three and four the same edition reports families through odd part 17. The full bound-five question for $7^n$ remains open here. The general results claimed in \cite{Z,H} do not give bound five.

\tagline{A limitation of the construction}
After six or more signed folds from a power of seven, multiplying the resulting denominator by seven while keeping the numerator fixed modulo the previous denominator always produces a quotient of at least 14. Theorem 8 also treats positive rational multipliers with numerator and denominator coprime to seven.
\newpage
\sect{2}{Two choices at every fold}
For a word $w=(a_1,\ldots,a_s)$ of positive integers set
\[
 A(d)=\begin{pmatrix}d&1\\1&0\end{pmatrix},\qquad
 M(w)=A(a_1)\cdots A(a_s)=\begin{pmatrix}q&h\\p&r\end{pmatrix}.
\]
If $a_s\ge2$, then $[0;w]=p/q$ in lowest terms. Indeed, prepending a digit $a$ to a fraction $x/y$ replaces it by $y/(ay+x)$. Since $0<x<y$, the new Euclidean quotient is exactly $a$, the remainder is $x$, and the gcd is unchanged. The last digit starts the induction with $1/a_s$.

Call $w$ \emph{admissible} at bound $K$ if $s\ge2$, all digits lie in $[1,K]$, and both outer digits lie in $[2,K-1]$. This is the endpoint condition S1 of \cite{M}. Its reversal is admissible, and $M(\rev w)=M(w)^{\mathsf T}$. Thus both $p$ and $h$ qualify for $q$.

\tagline{Lemma 2 (signed folding)}
For every admissible $w=Ud$ of denominator $q$ and numerator $p$, both $pq-1$ and $pq+1$ are admissible numerators at denominator $q^2$.

\begin{proof}
Write $M(U)=\left(\begin{smallmatrix}h&k\\r&v\end{smallmatrix}\right)$, so $q=dh+k$, $p=dr+v$ and $\delta=hv-kr=\pm1$. The standard normalized fold \cite{F,M} $U(d+1)(d-1)\rev U$ and its reverse are admissible. Their outer digits are the first digit of $U$, which is nonempty. The central product is
\[
 A(d+1)A(d-1)=\begin{pmatrix}d^2&d+1\\d-1&1\end{pmatrix}.
\]
Multiplication on the left by $M(U)$ and on the right by $M(U)^{\mathsf T}$ gives
\[
 \begin{pmatrix}q^2&pq+\delta\\pq-\delta&p^2\end{pmatrix}.
\]
Transposition exchanges the two off-diagonal entries. This yields both signs independently of the parity of the initial word.
\end{proof}

\tagline{Lemma 3 (multiplicity)}
Given $b$ distinct admissible numerators at $q\ge3$, one has
\[
 N_K(q^{2^j})\ge 2b\,2^j \qquad(j\ge0).
\]
\begin{proof}
If $p<p'$, then $pq+1<p'q-1$ since $q>2$. The two children of each parent are also distinct. Lemma 2 therefore doubles the number of admissible numerators at each step. All lie strictly below half the denominator, since the first digit is at least two and the word has length at least two. At the final level take their complements as well. Replacing the first digit $a$ by $1,a-1$ represents the complementary fraction and preserves the bound. All complements lie strictly above one half, and are pairwise distinct.
\end{proof}
\tagline{Explicit forms}
Dividing $pq\pm1$ by $q^2$ at each stage shows that the resulting fractions, before complementing, are exactly
\[
 \frac{p}{q}+\sum_{i=1}^{j}\frac{\varepsilon_i}{q^{2^i}},
 \qquad \varepsilon_i\in\{-1,1\},
\]
as $p$ runs through the starting list. Section 3 supplies the initial pairs for powers of seven.
\newpage
\sect{3}{The initial pairs and the exceptional odd part}
\begin{proof}[Proof of Theorem 1]
For each odd $3\le c\le73$ use the numerator $p$ on page 9 at $q=7^c$. Euclidean division gives an admissible word $w$, and its reversal has numerator $h\ne p$. The checks use the integer recurrence on page 9. Lemma 3 with $b=2$ proves \eqref{eq:count} for each row. A smaller bound automatically implies any larger one.

For $c=1$ use bound three throughout. At $q=7$ take $2,3,4,5$, and at $q=49$ take $13,15,18,19,30,31,34,36$. Their ordinary Euclidean quotients are at most three. At $q=7^4=2401$, the eight numerators
\[
 863,\quad881,\quad883,\quad909,\quad927,\quad930,\quad932,\quad992
\]
have all digits at most three, with both outer digits equal to two. Lemma 3 at level $j-2$ now gives $16\cdot2^{j-2}=2^{j+2}$ numerators for each $j\ge2$.
\end{proof}

\sect{4}{Finding the larger odd exponents}
We describe the search to make the certificates easy to reproduce. It uses the twisted folding setup of \cite{M}. Given a prefix with $M(w)=\left(\begin{smallmatrix}q&h\\p&r\end{smallmatrix}\right)$, $q=7^k$ and $\ell$ digits, put $z=7^{c-2k}$ for $c>2k$. For $0<t<z$ with $7\nmid t$, set
\[
 A=zq-ht,\qquad B=qt.
\]
When $A>B$, append the ordinary continued fraction of $A/B$ (including its integer part). The two entries of the resulting first column are
\[
 qA+hB=zq^2=7^c,\qquad pA+rB=pzq+(-1)^\ell t .
\]
Indeed, $A$ is coprime to $q$ and to $t$ because $7\nmid h t$ and $\gcd(z,t)=1$. This makes $(A,B)$ primitive. For $t=1$ the first new digit is at least six. To explore other $t$, a proposed digit $d$ imposes $0\le A-dB<B$. These inequalities cut out an integer interval because $A,B$ are affine in $t$. Recurse on $(B,A-dB)$, checking a zero remainder separately.

\tagline{A second example at exponent 47}
Use $k=18$, $p=511994984130790$, $h=511994984130792$, $\ell=42$ and $t=392467865$. This gives
\[
 pzq+t=1648575596350208335034150743036771087395.
\]
Its 110 quotients begin and end with 3 and are at most 5. The stronger bound-four example on page 1 uses another prefix. The proof needs only the final witnesses, and no unsuccessful search is used to infer nonexistence.

\sect{5}{Formal verification}
\Lean{Seven.Steps} checks Euclid through the final division. \Lean{Seven.Many} requires an injective indexing of the specified number of good numerators. The Lean kernel checks the digit lists, both signs, the exceptional small levels, and induction for unrestricted $j$. The search code and the Python checks are independent of this proof.
\newpage
\sect{6}{An obstruction to multiplying the denominator}
Doubling does not change the odd part of an exponent. A natural next construction would be to take a good fraction $p/q$, multiply $q$ by $m$, and try all numerators congruent to $p$ modulo $q$. This would change an exponent $n$ into $n+1$ for $m=7$ and $q=7^n$. We show that this particular construction necessarily fails after enough signed folds.

\tagline{Theorem 4 (denominator multiplication)}
Let $m\ge3$ and $q_0\ge4$ be integers with $m\mid q_0$. Take $0<p_0<q_0$ with $\gcd(p_0,m)=1$. With arbitrary signs $s_i\in\{-1,1\}$ define
\begin{equation}\label{eq:path}
 q_{i+1}=q_i^2,\qquad p_{i+1}=p_i q_i+s_i .
\end{equation}
For $j\ge m-1$ and every integer $0\le t<m$, put $P=p_j+tq_j$ and $Q=mq_j$. Then
\begin{equation}\label{eq:general}
  H(P,Q)\ \ge\ \lfloor 4m/3\rfloor-1 .
\end{equation}
If $\gcd(m,30)=1$ and either $q_0\in\{7,49\}$ or $q_0\ge56$, we have the stronger bound
\begin{equation}\label{eq:strong}
 \boxed{H(P,Q)\ \ge\ \lfloor 15m/7\rfloor-1 .}
\end{equation}
The signs, the initial numerator and the initial digits are otherwise unrestricted. Indeed $0<p_i<q_i$ at every step, $m\mid q_i$, and $p_{i+1}$ is a unit modulo $q_i$, hence also modulo $q_{i+1}$. So the displayed lifts are proper reduced fractions.

\tagline{Corollary 5}
With $q_0=7^c$ for any $c\ge1$, $7\nmid p_0$, $m=7$ and $j\ge6$, every such lift to denominator $7^{c\,2^j+1}$ has a partial quotient at least \key{14}. In particular at $n=65$, Theorem 1 supplies four or more fractions at bound five, while lifting a numerator obtained from $q_0=7$ by six signed folds cannot produce any of them.

\tagline{Numerical illustration}
At $n=65$ we may choose $p_0=1,\ldots,6$, six signs, and $t=0,\ldots,6$. Direct Euclidean division over the stated ranges gives a minimum of 27 over these $6\cdot2^6\cdot7=2688$ lifts. This separate finite check is independent of the uniform lower bound in Corollary 5.

\tagline{Lemma 6 (Euclidean area bound)}
If all quotients of $(Q,P)$ are at most $K$, then for integers $b,r$ with $b(bP-rQ)\ne0$ one has
\begin{equation}\label{eq:area}
 Q < (K+2)|b|\,|bP-rQ| .
\end{equation}
\begin{proof}
In the Euclidean algorithm write the current pair as $(E,D)$ and track $I,J$ with $0\le I\le J$, $J>0$, $Q=EJ+DI$. Start at $(Q,P,0,1)$. Maintain integers $u,v$ such that
\[
 |b|=|uI+vJ|\ge J,\qquad |bP-rQ|=|uE-vD| .
\]
Initially use $(u,v)=(r,b)$. If $D=0$ the nonzero error is at least $E$. If $D>0$ and the error is at least $D$, then $E<(K+1)D$ gives \eqref{eq:area}. Otherwise $u\ne0$, so change both signs if necessary to make $u>0$. Writing $E=dD+R$, the inequality $uE-vD<D$ forces $v\ge d$. Hence $|b|\ge I+dJ$. Pass to $(D,R,J,I+dJ)$ and coefficients $(v-du,u)$. The identities persist and the Euclidean algorithm terminates.
\end{proof}
\newpage
\sect{7}{An invariant for approximation vectors}
For integers $b,a$ at a pair $(p,q)$ write $e=bp-aq$ and introduce
\[
 \mathcal E_q(b,e)=q^2|be|+(q+2)(b^2+e^2),\qquad
 \Phi_q(b,e)=\mathcal E_q(b,e)/q^3 .
\]
The first term of $\Phi_q$ is $|be|/q$. The other terms allow us to retain the same strict upper bound on $\Phi$ during subsequent folds.

\tagline{Lemma 7}
For $q\ge4$, either sign $s$, and $(p',q')=(pq+s,q^2)$, each of the following two choices has $\Phi_{q'}(b',e')\le\Phi_q(b,e)$, where $e'=b'p'-a'q'$.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
& $b'$ & $a'$ & $e'$\\
\midrule
Unchanged pair & $b$ & $a$ & $qe+sb$\\
Reflected pair & $b-sqe$ & $a-spe$ & $sb$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
The error identities follow by expansion. Write $B=|b|$, $E=|e|$. By symmetry, the absolute values of the two new coordinates can be ordered as $B$ and a number no greater than $qE+B$. Expand the difference as follows.
\begin{align*}
 q^3\mathcal E_q(B,E)-\mathcal E_{q^2}(B,qE+B)
  ={}&(q^3+2q)(B-E)^2\\
     &+(q^3-2q^2-2q-4)(B^2+E^2)+4E^2 .
\end{align*}
For $q\ge4$ every coefficient on the right is nonnegative. Divide by $q^6$ to obtain the assertion.
\end{proof}

\tagline{Propagation modulo $m$}
Suppose initially $b$ is a unit modulo $m$ and $\Phi_{q_0}(b,e)<\rho$ for some $\rho>0$. Call a residue $k$ covered if there is such a pair at the current level with $a+kb\equiv0\pmod m$. The initial set of covered residues is nonempty. Under either transformation $b'\equiv b\bmod m$ and $e\equiv bp\bmod m$. Lemma 7 shows that the next set contains both the current set and its translate by $sp^2$. Indeed, for the reflected pair,
\[
 a'+(k+sp^2)b'\equiv a-spe+kb+sp^2b\equiv a+kb\equiv0\pmod m .
\]
The shift is a unit modulo $m$, independent of the chosen approximation. Repeated addition of a unit visits every residue, so a nonempty proper set cannot contain its entire translate. The number of covered residues increases by at least one until it reaches $m$, and stays there.

\tagline{Consequences for the lifted quotients}
At level $j\ge m-1$ use the residue of $t$ and take $r=(a+tb)/m$. Then
\[
 bP-rQ=bp_j-aq_j=e,\qquad |be|<\rho q_j .
\]
Both $b$ and $e$ are units modulo $m$. Lemma 6 gives $mq_j<(H(P,Q)+2)\rho q_j$, whence $H(P,Q)\ge\lfloor m/\rho\rfloor-1$. It remains to produce an initial pair at $\rho=3/4$ and, under the extra conditions, at $\rho=7/15$.
\newpage
\sect{8}{Initial approximations and the sharper constant}
\begin{proof}[Completion of the proof of Theorem 4]
Write $p=p_0$ and $q=q_0$. First take $b=1$ and $a$ the nearest integer to $p/q$. The equality $2p=q$ is impossible since $m\mid q$, $p$ is a unit modulo $m$, and $m\ge3$. Thus $2|e|\le q-1$. We obtain
\[
 4\mathcal E_q(1,e)\le 2q^2(q-1)+(q+2)\big(4+(q-1)^2\big)
   = 3q^3-2q^2+q+10 < 3q^3 .
\]
Section 7 with $\rho=3/4$ gives \eqref{eq:general}.

For the stronger assertion it suffices to take $0<p/q\le1/2$. Replacing $p$ by $q-p$ and $a$ by $b-a$ negates the error and leaves the bound unchanged. Set $x=p/q$ and use this table for $q=49$ or $q\ge56$.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\headrow{Interval for $x$}& $b$ & $a$ & $w$ & $d$\\
\midrule
$0<x\le170/500$ & 1 & 0 &170&49\\
$170/500<x\le191/500$ &3&1&73&49\\
$191/500<x\le200/500$, $q\ge56$ &5&2&45&56\\
$191/500<x\le200/500$, $q=49$ &5&2&42&49\\
$200/500<x\le1/2$ &2&1&100&49\\
\bottomrule
\end{tabular}
\end{center}
\noindent Each row gives $500|e|\le wq$ and $q\ge d$. In the fourth row $p=19$. For $q=7$ use $(b,a,w,d)=(1,0,143,7)$ if $p\le2$, and $(2,1,72,7)$ if $p=3$. All the chosen $b$ divide 30, so each is a unit modulo $m$. In every case
\[
 \Phi_q(b,e)\le
 \frac{bw}{500}+\left(1+\frac2d\right)
 \left(\frac{b^2}{d^2}+\frac{w^2}{500^2}\right)<\frac{7}{15}.
\]
The last comparison involves only the indicated integers. The largest right-hand expression, in the third row, is below $.466646$. This proves \eqref{eq:strong}.
\end{proof}

\tagline{Which constructions are excluded}
The usual obstruction to the classical odd fold in \cite{M} concerns a new denominator $7^r q^2$ with a fixed original prefix and twist one. Here the numerator may be any lift of $p_j$ modulo $q_j$. The argument uses the preceding signed folds. It allows different signs at every step and places no digit restriction on $p_0/q_0$. Other choices of numerator, including the twisted construction of Section 4, remain possible.

\tagline{Kernel checks}
In the namespace \Lean{Seven.Lift}, the theorems \Lean{no\_lift} and \Lean{no\_lift\_strong} prove the two general bounds. For powers of seven, \Lean{seven\_lift} takes an arbitrary Boolean sign sequence and excludes every $K\le13$. The theorem \Lean{contrast\_65} combines the two results at $n=65$.
\newpage
\sect{9}{Rational changes of the numerator}
A way to change a numerator before lifting is to multiply it by $r$ and by the inverse of $u$ modulo $q_j$. For example, $u=2$, $r=1$ amounts to halving the numerator after adding a suitable multiple of $q_j$.

\tagline{Theorem 8}
Assume the hypotheses and recurrence of Theorem 4. Let $r,u$ be coprime positive integers, $R=ru$, and $\gcd(R,q_0)=1$. At level $j$ choose any integers $P,t$ satisfying
\begin{equation}\label{eq:rational}
  0<P<Q=mq_j,\qquad uP=rp_j+tq_j .
\end{equation}
Then
\begin{equation}\label{eq:product}
 \boxed{\displaystyle H(P,Q)\ge\lfloor 4mR/3\rfloor-1}
 \qquad\text{if}\qquad
 j\ge
 \begin{cases}
 mR^2-1 & \text{if }u=1,\\
 2mR^2-3 & \text{in general}.
 \end{cases}
\end{equation}
At these levels $p_j$ is coprime to $q_j$. Since both $r$ and $u$ are units modulo $q_j$, so is $P$. Every prime divisor of $Q$ divides $q_j$, which proves that $P/Q$ is reduced. Both $t$ and the choice of signs are unrestricted apart from \eqref{eq:rational}.

\tagline{Proof of Theorem 8, first part}
Put $N=mR^2$. At level $i$, write $p=p_i$, $q=q_i$ and call $(b,a)$ admissible here if $b\equiv1\bmod m$ and $\Phi_q(b,bp-aq)<3/4$. Record the set $S_i$ of the triples
\[
 (a\bmod m,\ b\bmod R,\ a\bmod R)
\]
of all such pairs. The unchanged choice of Lemma 7 gives $S_i\subseteq S_{i+1}$. The nearest integer construction of Section 8 starts with $b=1$. At level 1 its two children have different first coordinates, since $sp_0^2$ is a unit modulo $m$. Thus $2\le |S_1|\le N$. At each $i\ge1$ we also have an admissible pair of error $e=bp-aq=\pm1$, by keeping that initial pair unchanged until reflecting it at the last step.

Some $1\le i\le N-1$ satisfies $S_i=S_{i+1}$, since otherwise $|S_N|\ge N+1$. At any such equality, with $s=s_i$, Lemma 7 gives closure of $S_i$ under
\[
 T(b,a)=(b-sqe,a-spe),\qquad
 T^k(b,a)=(b-ksqe,a-kspe)\quad(k\ge0).
\]
Indeed the triple determines its image, since $b\bmod m$ is fixed. Computing the error against the \emph{same} $p,q$ leaves $e$ unchanged. We iterate on triples, each time using an admissible representative. The displayed integer iterates need not themselves be admissible.

If $u=1$, start with error $\pm1$. Choose $k$ so that $b-ksqe\equiv0\bmod r$ and $r(a-kspe)+t\equiv0\bmod m$. The coefficient $sqe$ is a unit modulo $r$ since $q=q_0^{2^i}$, and $rspe$ is a unit modulo $m$ since $m\mid q_0$. Also $\gcd(m,r)=1$. The Chinese remainder theorem therefore gives a simultaneous choice. This triple persists through level $j$. We finish both cases together on the next page.
\newpage
\sect{10}{Two consecutive equalities}
\tagline{Proof of Theorem 8, continued}
For the general bound take $1\le i\le 2N-3$ with
\[
 S_i=S_{i+1}=S_{i+2}.
\]
Otherwise each inclusion $S_{2k+1}\subseteq S_{2k+3}$ for $0\le k\le N-2$ is strict, forcing $|S_{2N-1}|\ge N+1$. Use $p,q,s,T$ as before. Write $f=s_{i+1}$ and let $T'$ be the corresponding map for $p'=pq+s$, $q'=q^2$ and sign $f$.

The common set is closed under $T^{-1}$, since $T^{mR}$ acts trivially on triples. It is also closed under $T'$. These maps give a vertical translation
\begin{equation}\label{eq:vertical}
 T^{-1}(T')^k T(b,a)=(b,a-kfb).
\end{equation}
To check it, the error of $T(b,a)$ against $p',q'$ is $sb$. Thus $(T')^k$ subtracts $kfsb(q^2,pq+s)$ from $T(b,a)$. As $T$ is linear and $T(0,1)=s(q^2,pq+s)$, this is exactly $T(b,a-kfb)$.

Starting with error $\pm1$, use a power of $T$ to arrange $b\equiv r\bmod R$, which is possible since $sqe$ is a unit modulo $R$. Now \eqref{eq:vertical} preserves $b$. Choose its exponent $k$ so that
\[
 r(a-kfb)+t\equiv0\pmod m,\qquad a-kfb+t\equiv0\pmod u .
\]
Here $b$ is 1 modulo $m$ and $r$ modulo $u$. The two coefficients are units and $\gcd(m,u)=1$, so again the Chinese remainder theorem applies.

\tagline{Conclusion in both cases}
At level $j$ the chosen triple has an admissible representative $(B,A)$ with $B\equiv r\bmod R$, $rA+t\equiv0\bmod m$, and $A+t\equiv0\bmod u$. Write $B=rd$. Then $d\equiv1\bmod u$, and $rd\equiv1\bmod m$. Consequently $A+td$ is divisible by both $m$ and $u$. Write $A+td=mu\ell$. We obtain
\[
  E=Bp_j-Aq_j=u(dP-\ell Q),\qquad
  R|d|\,|dP-\ell Q|=|BE|<3q_j/4 .
\]
Both $B$ and $E$ are units modulo $m$, so neither factor on the left vanishes. Lemma 6 yields $mq_j<(H(P,Q)+2)\,3q_j/(4R)$, proving \eqref{eq:product}.\hfill$\square$

\tagline{Powers of seven}
For $m=7$, $q_0=7^c$, $c\ge1$, and $7\nmid R$, any lift with $H(P,Q)\le5$ must have $14R^2>j+3$. Thus even a finite set of fixed rational multipliers fails eventually. The following thresholds suffice for every sign sequence. The first row uses Corollary 5.

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lcrr@{}}
\toprule
\headrow{Multiplier} & \headrow{Congruence modulo $q_j$} & \headrow{From level $j$} & \headrow{Lower bound for $H$}\\
\midrule
$1$ & $P\equiv p_j$ & 6 & 14\\
$2$ & $P\equiv 2p_j$ & 27 & 17\\
$1/2$ & $2P\equiv p_j$ & 53 & 17\\
$2/3$ & $3P\equiv 2p_j$ & 501 & 55\\
\bottomrule
\end{tabular}
\end{center}
\noindent The Lean theorems for the two thresholds in \eqref{eq:product} are \Lean{scaled\_seven} and \Lean{rational\_seven} in \Lean{Seven.Lift.Scale}.
\newpage
\sect{11}{Certificate table}
For each $p$ below, divide $7^c$ by $p$ and continue Euclid to remainder zero. Check that the final divisor is 1 and the $\ell$ digits obey the endpoint and size conditions. Starting at $(h,q)=(0,1)$, update $(h,q)\gets(q,aq+h)$ per digit $a$. Check $q=7^c$ and $h\ne p$. The final two columns give $\ell$ and the first and last digits.

\begin{center}
\begingroup\fontsize{9.3}{11.25}\selectfont
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.035}
\begin{tabular}{@{}rr>{\ttfamily}r rr@{}}
\toprule
$c$ & $K$ & \normalfont Numerator $p$ & $\ell$ & $a_1,a_\ell$\\
\midrule
3 & 3 & 131 & 10 & 2,2 \\
5 & 3 & 6521 & 15 & 2,2 \\
7 & 3 & 314576 & 21 & 2,2 \\
9 & 3 & 15413700 & 29 & 2,2 \\
11 & 3 & 755276458 & 32 & 2,2 \\
13 & 3 & 37008490475 & 41 & 2,2 \\
15 & 3 & 1813218360514 & 44 & 2,2 \\
17 & 3 & 88847711825370 & 49 & 2,2 \\
19 & 3 & 4400989028474996 & 52 & 2,2 \\
21 & 3 & 215648462427353547 & 58 & 2,2 \\
23 & 3 & 10566774658879350588 & 60 & 2,2 \\
25 & 3 & 520325367348793201507 & 72 & 2,2 \\
27 & 3 & 25495943000103870831549 & 81 & 2,2 \\
29 & 3 & 1247221185093203706621062 & 83 & 2,2 \\
31 & 3 & 60259577359009082076988669 & 89 & 2,2 \\
33 & 3 & 2952719290582687519103584475 & 95 & 2,2 \\
35 & 3 & 144700724719958895834610047909 & 102 & 2,2 \\
37 & 3 & 6826470674407582595447181777760 & 99 & 2,2 \\
39 & 3 & 347414629438643123773356905743041 & 111 & 2,2 \\
\midrule
41 & 4 & 17021839121485287055993246221544318 & 112 & 2,2 \\
43 & 4 & 834140722112419867960455918930101227 & 116 & 2,2 \\
45 & 4 & 40872895383508573530062450709850398778 & 117 & 2,3 \\
47 & 4 & 2002844289035987393922892535583558381216 & 129 & 2,3 \\
49 & 4 & 98139370162763382302221731934764998562185 & 135 & 2,2 \\
51 & 4 & 4860574185756892469589271068517426633004938 & 130 & 2,3 \\
53 & 4 & 226863625958017975066198308454152698724891999 & 144 & 2,3 \\
\midrule
55 & 5 & 9503709665520671916042226611811546247664667387 & 133 & 3,4 \\
57 & 5 & 465681773610512923886069103978765766139697925013 & 130 & 3,2 \\
59 & 5 & 22818406906915133270417386094959522540032110885330 & 133 & 3,2 \\
61 & 5 & 1118101938438841530250451918653016604495754219439937 & 152 & 3,2 \\
63 & 5 & 66560385199460372368623973358048913006379164613568020 & 163 & 2,2 \\
65 & 5 & 3261340912522324596321445293827272975844984290120636066 & 170 & 2,4 \\
67 & 5 & 159792180063546456055669301637371722317563699228316863690 & 192 & 2,4 \\
69 & 5 & 7830479409091635800329610064766858187215028898256616857840 & 178 & 2,2 \\
71 & 5 & 383707375157049537910177217462521309750103795345796426317048 & 188 & 2,3 \\
73 & 5 & 18804829052969233885692513377741125001345666693147970984277903 & 177 & 2,4 \\
\bottomrule
\end{tabular}
\endgroup
\end{center}
\vspace{-6pt}
\newpage
\sect{12}{Reproducing the finite checks}
The table on the preceding page is sufficient to verify the seeds without repeating the search. For each row, take the listed numerator $p$ and compute $q=7^c$ by integer exponentiation. The following procedure returns the digit bound and the penultimate denominator. All divisions in the loop are Euclidean.
\begin{quote}
\begin{verbatim}
x, y = q, p
h, d = 0, 1
digits = []
while y:
    a, r = divmod(x, y)
    digits.append(a)
    h, d = d, a*d + h
    x, y = y, r
assert x == 1 and d == q
assert digits[-1] >= 2
return max(digits), h
\end{verbatim}
\end{quote}
Compare the length and endpoints with the table before using the folding argument. In particular the last exact division contributes a digit. Omitting it can lower the reported maximum.

\tagline{The separate check at exponent 65}
Start with $q=7$ and the set $P=\{1,\ldots,6\}$. Repeat the simultaneous update
\[
 (P,q)\longleftarrow
 \bigl(\{pq+\epsilon:p\in P,\ \epsilon\in\{-1,1\}\},q^2\bigr)
\]
six times. Evaluate the digit maximum above for $(p+tq,7q)$ with $p\in P$ and $0\le t<7$. The minimum is 27. This calculation concerns only the prescribed residue classes. Theorem~1 supplies other numerators for the same denominator.

\begingroup\small
\renewcommand{\refname}{\normalsize\sffamily\color{Ink}References and scope of comparison}

\noindent{\sffamily\color{Note}AI disclosure. OpenAI Codex developed the arguments, performed the searches, wrote the Lean proofs and drafted the manuscript.}
\endgroup
\end{document}